\documentclass[11pt]{article}
\usepackage[margin=0.84in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\title{A native Perron--Frobenius spectral certificate for the weighted periodic C19 stencil}
\author{Greg D. Partin\\Emergent Physics Lab\\\small ORCID: \href{https://orcid.org/0009-0004-0327-6528}{0009-0004-0327-6528}}
\date{January 4, 2027 \quad $\cdot$ \quad Version 1.1}
\begin{document}
\maketitle
\begin{abstract}
The fixed, action-derived C19 spatial adjacency on a finite periodic cubic box has exact weighted degree 24 and a strictly positive constant eigenfield. We formalize an upper bound on every nonzero real exact eigenpair, an explicit strict upper-edge gap on mean-zero fields, and uniqueness of the top real mode. An auxiliary nonnegative bond-sum-of-squares identity and the native face--edge triangle exclude eigenvalue $-24$, even though the ordinary periodic stencil has no positive diagonal. Consequently every nonzero nonconstant real exact eigenfield has eigenvalue of modulus strictly below 24, and any nonzero nonnegative exact eigenfield is strictly positive. The normalized adjacency preserves constants, order, pointwise intervals and the spatial sum. For a supplied finite family of exact nonconstant real modes, the formalization proves one common subunit ratio that bounds every finite power of this auxiliary operator at every site. The Lean 4 proof reuses the accepted native Cheeger spring bound and credits the existing general Perron--Frobenius formalization by Michael R. Douglas. It is a spatial spectral certificate, not a nonlinear physical-time stability theorem, a general spectral decomposition theorem, or empirical validation.
\end{abstract}

\section{Native weights and spatial operator}
Let $L$ be a positive integer and $V_L=(\Z/L\Z)^3$. The action-derived stencil contains six directed face offsets (weight 2) and twelve directed edge offsets (weight 1), denoted by $D$ and weights $w_d$. The center is the reference site, not a nineteenth adjacency bond. Define
\begin{equation}
 A_{ij}=\sum_{d\in D:\,i+d=j} w_d,\qquad
 (Au)_i=\sum_{j\in V_L} A_{ij}u_j.
 \label{eq:adj}
\end{equation}
In particular, coincident destinations of different listed offsets retain the sum of their weights. The weighted degree is $6\cdot2+12\cdot1=24$ at every site, including when a small periodic box identifies destinations. The matrix is symmetric and entrywise nonnegative by native reversal and positive weights. The owner imports this actual weight matrix, the action-to-spring bridge and the previously proved Cheeger bound rather than selecting a different graph model \cite{core,cheeger}.

Write $N(u)=\sum_i u_i^2$ for a real field and $Q(u)=\sum_i u_i(Au)_i$ for its quadratic adjacency form. The native Laplacian is $24I-A$. Its directed weighted spring energy is
\begin{equation}
 E_-(u)=\sum_{i,j}A_{ij}(u_i-u_j)^2=2\left(24N(u)-Q(u)\right).
 \label{eq:spring}
\end{equation}
The factor of two corresponds to the directed sum; it is not an arbitrary normalization of the action. A real exact eigenpair means $Au=\mu u$ at all sites. We only infer a spectral conclusion for a nonzero field unless the statement explicitly concerns zero fields.

\section{The upper edge and positive uniform eigenfield}
For any $c\in\R$, $A(c\mathbf 1)=24c\mathbf 1$, so the constant unit field is a nonzero strictly positive exact eigenfield at 24. If $Au=\mu u$ and $u\ne0$, then $Q(u)=\mu N(u)$ and $N(u)>0$. Equation~\eqref{eq:spring} is nonnegative, yielding $\mu\le24$.

The prior finite periodic Cheeger result supplies an explicit bound on the native spring form for $L\ge2$, $u\ne0$ and $\sum_i u_i=0$:
\begin{equation}
 E_-(u)\ge 24\left(\frac1{24L}\right)^2 N(u).
 \label{eq:gap}
\end{equation}
Combining \eqref{eq:spring} and \eqref{eq:gap} on an exact mean-zero eigenfield proves
\begin{equation}
 \mu\le24-12\left(\frac1{24L}\right)^2
 =24-\frac1{48L^2}<24.
 \label{eq:upper}
\end{equation}
The bound is dimensionless and uses the previously verified geometry-dependent coefficient. It need not be optimal.

To prove uniqueness of the top mode, center and scale an eigenfield at 24 by subtracting its spatial sum from the field multiplied by the number of sites. The resulting field has zero sum and, by linearity and the constant-field identity, remains an exact eigenfield at 24. If it were nonzero, (\ref{eq:upper}) would give a contradiction. Therefore the original field is constant. Side one is a singleton, and the owner treats it separately, so no nonconstant-mode hypothesis is imposed on an empty class of modes.

In addition, symmetry implies column sums 24. Thus for any eigenpair, $(\mu-24)\sum_i u_i=0$. A nonconstant nonzero exact periodic eigenfield has zero sum, and a nonzero nonnegative eigenfield has strictly positive sum; it must have $\mu=24$. Top-mode uniqueness then proves strict pointwise positivity for $L\ge2$.

\section{The lower edge: the native triangle}
Introduce the \emph{auxiliary} signless form
\begin{equation}
 E_+(u)=\sum_{i,j} A_{ij}(u_i+u_j)^2
 = E_-(u)+4Q(u)=2(24N(u)+Q(u)).
 \label{eq:signless}
\end{equation}
It is not a new action term. On a nonzero exact real eigenfield its nonnegativity gives $\mu\ge-24$. Equality would force every positive-weight neighboring pair to satisfy $u_{i+d}=-u_i$, since each term in the finite sum of squares is nonnegative.

The C19 stencil has the actual two-face/one-edge closed triangle: for $e_x=(1,0,0)$ and $e_y=(0,1,0)$, the path $i\to i+e_x\to i+e_x+e_y$ reaches the same vertex as the edge offset $e_x+e_y$ from $i$. Both face weights and the edge weight are strictly positive. The path would change the sign twice, while the direct edge would change it once; consequently $u_i=-u_i$, and $u_i=0$. This holds for every site, including periodic coincidences. The equality case is impossible for a nonzero field, proving $\mu>-24$ for all $L\ge1$.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(110,48)
 \put(18,8){\circle*{1.8}}
 \put(85,8){\circle*{1.8}}
 \put(85,40){\circle*{1.8}}
 \put(18,8){\line(1,0){67}}
 \put(85,8){\line(0,1){32}}
 \qbezier(18,8)(51.5,24)(85,40)
 \put(0,2){\makebox(24,5)[l]{$i:\ u_i$}}
 \put(87,5){\makebox(23,5)[l]{$i+e_x:\ -u_i$}}
 \put(87,38){\makebox(24,5)[l]{$i+e_x+e_y$}}
 \put(38,2){\makebox(35,5){face: weight 2}}
 \put(87,20){\makebox(25,5)[l]{face: weight 2}}
 \put(27,31){\makebox(42,5){edge: weight 1}}
 \put(38,42){\makebox(45,5){two faces: $+u_i$}}
 \put(0,39){\makebox(45,5){one edge: $-u_i$}}
\end{picture}
\caption{The exact face--edge triangle contradicts a nonzero alternating-sign mode at the lower spectral edge. The diagram is a schematic of three positive native links, not an additional interaction or a trajectory.}
\end{figure}

Combining both strict exclusions proves the certificate
\begin{equation}
 Au=\mu u,\quad L\ge2,\quad u\ne0,\quad u\text{ nonconstant}
 \quad\Longrightarrow\quad |\mu|<24.
 \label{eq:strict}
\end{equation}
The classical general Perron--Frobenius theorem is not new. Douglas has an independently available formal proof in LeanPool \cite{douglas}. Its \texttt{Matrix.IsIrreduciblePF} hypothesis includes a positive diagonal entry, which the ordinary C19 periodic adjacency for $L\ge2$ does not have. Our native proof does not assume that hypothesis or claim the original general theorem: it establishes the concrete spatial certificate with the imported Cheeger gap and actual face--edge triangle.

\section{Auxiliary normalized adjacency powers}
Define $P=A/24$. Nonnegativity and row sums one make $P$ a positive averaging operator: it preserves constant fields, order and pointwise intervals. From symmetry, the column sums are also one, hence $\sum_i(Pu)_i=\sum_i u_i$. These identities hold for each finite iterate, including preservation of the mean-zero sector.

If $Au=\mu u$, then the exact finite-power identity is
\begin{equation}
 (P^n u)_i=(\mu/24)^n u_i,
 \qquad |(P^n u)_i|=|\mu/24|^n|u_i|.
 \label{eq:mode}
\end{equation}
For nonzero nonconstant periodic exact real modes and $L\ge2$, (\ref{eq:strict}) establishes a subunit ratio $|\mu/24|<1$. Suppose a finite index set $S$ supplies such modes $u_a$ and exact eigenvalues $\mu_a$. The proof establishes linearity of finite synthesis and
\begin{align}
 P^n\left(c\mathbf 1+\sum_{a\in S}u_a\right)_i
 &=c+\sum_{a\in S}(\mu_a/24)^n(u_a)_i,\\
 \left|P^n\left(c\mathbf 1+\sum_{a\in S}u_a\right)_i-c\right|
 &\le r^n\sum_{a\in S}|(u_a)_i|,
 \label{eq:bound}
\end{align}
whenever $r$ bounds the finite family of ratios. The accepted theorem selects a single $0\le r<1$ for the supplied family, before quantifying over every $n\in\mathbb{N}$ and every site $i$. This is stronger than asserting only a possibly different ratio for each fixed iteration. The separate finite-common-ratio lemma chooses the family bound because each supplied nonconstant mode has subunit ratio. This is a finite supplied-mode estimate; no generally available eigenbasis, complex-spectrum decomposition, or universal rate for arbitrary initial fields is claimed. The auxiliary powers $P^n$ are not the centered two-field physical update.

\section{Independent finite-size controls (not additional Lean claims)}
As an independent exact arithmetic check, we generated the integer adjacency directly from the eighteen directed offsets, with periodic destination coincidences combined by addition. We then factored the characteristic polynomial of the resulting exact integer matrix, without using the native Lean proof or a numerical eigensolver. Every row sums to 24 and every examined matrix is symmetric and nonnegative. Table~\ref{tab:controls} reports eigenvalue multiplicities and the largest nonconstant absolute normalized ratio for each finite matrix. Such computations are small-size controls, not a proof of (\ref{eq:strict}) for arbitrary $L$ or a separately machine-checked Lean eigensystem census.
\begin{table}[ht]
\centering
\begin{tabular}{rrl r}
\toprule
$L$ & sites & eigenvalues (multiplicity) & ratio \\
\midrule
1 & 1 & $24\,(1)$ & --- \\
2 & 8 & $-8\,(3),\ 0\,(4),\ 24\,(1)$ & $1/3$ \\
3 & 27 & $-3\,(20),\ 6\,(6),\ 24\,(1)$ & $1/4$ \\
4 & 64 & $-8\,(3),\ -4\,(30),\ 0\,(12),\ 4\,(12),\ 12\,(6),\ 24\,(1)$ & $1/2$ \\
\bottomrule
\end{tabular}
\caption{Exact integer characteristic-polynomial controls. The ratio column is computed independently from these finite spectra.}
\label{tab:controls}
\end{table}
In particular these examples do not justify a monotone dependence of the ratio on box side, since the computed values are not monotone.

\section{Formalization and reproducibility}
The owner proof and two direct model-specific dependencies are pinned at the following immutable revisions:
\begin{small}
\begin{flushleft}
Owner accepted-review parity \cite{owner}: \texttt{e70ef41fe64fe9e84a60a8f36afc5cd624a6cd5e}\\
C19Core: \texttt{8a93eee2bf11813d8aabc2bec2dac035f96df7a2}\\
LeanCheegerDerivation: \texttt{f158bf7d914061cae12b5437f38d0bab6baa45607}
\end{flushleft}
\end{small}
The exact owner backport of the accepted review strengthening passed both protected checks. The exact merged direct-main run \cite{build} passed the full 9,035-job production build and \texttt{Audit.lean}, with fourteen printed theorem axiom reports using only Lean's standard \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Key completed declarations in the source and audit include:
\begin{itemize}
\item \texttt{nativeAdjacency\_row\_sum}, \texttt{native\_spring\_energy\_deficit};
\item \texttt{periodic\_mean\_zero\_eigenvalue\_le\_explicit}, \texttt{periodic\_top\_eigenfield\_constant};
\item \texttt{periodic\_face\_edge\_triangle}, \texttt{periodic\_nativeEigenvalue\_gt\_neg\_24};
\item \texttt{periodic\_nonconstant\_eigenvalue\_abs\_lt\_24};\linebreak \texttt{periodic\_nonnegative\_eigenfield\_positive};
\item \texttt{periodic\_nonconstant\_mode\_decay\_factor}, \texttt{periodic\_finite\_modes\_common\_decay}.
\end{itemize}
Reproduce using the pinned dependencies:\par\noindent{\small\texttt{lake build LeanPerronFrobeniusDerivation; lake env lean Audit.lean}}\par LeanPool PR \#1887 merged on January 4, 2027 \cite{pool}, at the immutable accepted revision referenced in \cite{accepted}. The accepted review strengthened the common-ratio quantifier as described above, and owner parity PR \#4 backported the change \cite{parity}. LeanPool acceptance concerns the formal mathematical statements, not their physical applicability.

\section{Scope and conclusion}
The result fixes the top real mode, rules out both extreme spectral values for nonconstant real modes, and provides finite normalized spatial comparison estimates. It does not change the action. It does not prove the full centered nonlinear coupled time evolution is a stochastic average, derive a physical relaxation or viscosity coefficient, establish electron transport, or show a continuum limit or agreement with experiment. The mathematical statement is conditional on the specified native lattice operator and exact eigenfield hypotheses. The local graph mechanism at the opposite edge is the essential extra geometric feature: the two-face path and the direct edge frustrate uniform alternation.

\section*{Acknowledgments and availability}
The author acknowledges Michael R. Douglas for the existing generic LeanPool Perron--Frobenius formalization and credits the earlier Cheeger and C19Core formalizations for the native energy and weight results. ChatGPT and Codex assisted the research, Lean proof development, verification, arithmetic checks and manuscript preparation under the author's direction. The original owner Lean code is available under the MIT license. Manuscript license: CC BY-NC-ND 4.0.

\paragraph{LeanPool acknowledgment and contributor provenance.} The author thanks the LeanPool maintainers and reviewers for formal-source review, integration and reproducibility checks. Formal verification concerns the mathematical statements under their stated hypotheses; it does not constitute journal peer review, experimental validation or endorsement of the physical model. We specifically credit the reviewer revision by Vasily Ilin (GitHub: Vilin97), establishing one common subunit decay ratio for the supplied finite family before quantifying over every auxiliary iteration and site. That accepted strengthening is included in the owner backport and this paper. Michael R. Douglas remains separately credited for the existing generic Perron--Frobenius formalization. The current accepted proof is \href{https://github.com/LeanPool/lean-pool/pull/1887}{LeanPool PR 1887}, merged 2027-01-04 (UTC), \href{https://github.com/LeanPool/lean-pool/commit/3ba7447292e318728fa5152ea1a1ead3f07f5d07}{immutable merge 3ba74472}. Documented reviewer source: \href{https://github.com/LeanPool/lean-pool/commit/8637d039cbdd9fc5c9f695d7e054c9a35ba11128}{8637d039}. This acknowledgment-only edition changes neither the mathematical statements nor the source pins of the earlier manuscript.


\begin{thebibliography}{9}\small\raggedright\setlength{\itemsep}{2pt}
\bibitem{core} G. D. Partin, \emph{C19Core}, exact proof revision, \url{https://github.com/gpartin/C19Core/tree/8a93eee2bf11813d8aabc2bec2dac035f96df7a2}.
\bibitem{cheeger} G. D. Partin, \emph{LeanCheegerDerivation}, exact imported revision, \url{https://github.com/gpartin/LeanCheegerDerivation/tree/f158bf7d914061cae12b5437f38d0bab6baa45607}.
\bibitem{douglas} M. R. Douglas, \emph{Perron--Frobenius Theorem for Nonneg Matrices}, LeanPool, \url{https://github.com/LeanPool/lean-pool/blob/2619861d4e5d89c935979c3e3d20bb463e855aa5/LeanPool/SpectralPositivity/Matrix/PerronFrobenius.lean}.
\bibitem{owner} G. D. Partin, \emph{LeanPerronFrobeniusDerivation}, immutable source, \url{https://github.com/gpartin/LeanPerronFrobeniusDerivation/tree/e70ef41fe64fe9e84a60a8f36afc5cd624a6cd5e}.
\bibitem{build} Exact direct-main owner verification run 53604339513, \url{https://github.com/gpartin/LeanPerronFrobeniusDerivation/actions/runs/53604339513}.
\bibitem{pool} LeanPool PR \#1887, \emph{C19 Perron--Frobenius: native spatial spectral certificate}, \url{https://github.com/LeanPool/lean-pool/pull/1887}.
\bibitem{accepted} LeanPool exact merged revision, \url{https://github.com/LeanPool/lean-pool/commit/3ba7447292e318728fa5152ea1a1ead3f07f5d07}.
\bibitem{parity} Exact owner accepted-review parity PR \#4, \url{https://github.com/gpartin/LeanPerronFrobeniusDerivation/pull/4}.
\end{thebibliography}
\end{document}